\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathcal{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\lip}[1]{\lVert #1\rVert_{\mathrm{Lip}}}
\newcommand{\sat}[1]{\mathrm{S}(#1)}
\allowdisplaybreaks[1]

\title[Schauder bases in Lipschitz-free spaces]
  {Schauder bases in Lipschitz-free spaces\\ over Banach spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{11 December 2026}
\hypersetup{
  pdftitle={Schauder bases in Lipschitz-free spaces over Banach spaces},
  pdfauthor={Samir Hamad}
}

\begin{document}

\begin{abstract}
If a Banach space $X$ has a Schauder basis with basis constant $b$,
then its Lipschitz-free space $\F(X)$ has a Schauder basis with
basis constant at most $K b$ for an absolute constant $K$. In particular,
$\F(\ell_2)$ and $\F(c_0)$ have Schauder bases. We construct commuting
projections onto the free spaces of nested finite grids whose mesh sizes
decrease rapidly from one coordinate to the next. To obtain a basis,
we enlarge each difference space by a copy of the preceding projection
range without changing the isomorphism class of $\F(X)$.
\end{abstract}

\maketitle

\section{Introduction}

We work over the reals until the last remark.
Let $(M,d,0)$ be a pointed metric space. We denote by $\Lip_0(M)$
the Banach space of all real-valued Lipschitz functions on $M$ which
vanish at $0$, endowed with the norm
\[
  \lip{f}=\sup_{x\ne y}\frac{\abs{f(x)-f(y)}}{d(x,y)}.
\]
For $x\in M$ let $\delta_x(f)=f(x)$. The Lipschitz-free space over $M$ is
\[
  \F(M)=\overline{\spn\{\delta_x:x\in M\}}\subset\Lip_0(M)^* .
\]
One has $\norm{\delta_x-\delta_y}=d(x,y)$, and the natural pairing
identifies $\F(M)^*$ isometrically with $\Lip_0(M)$.

Godefroy and Kalton \cite[Theorem~5.3]{GK} proved that a Banach space
$X$ has the $\lambda$-bounded approximation property if and only if
$\F(X)$ does. Lancien and Perneck\'a \cite[Theorem~3.1]{LP} obtained
monotone finite-dimensional decompositions of $\F(\ell_1)$ and
$\F(\ell_1^d)$. H\'ajek and Perneck\'a \cite[Theorem~3.1]{HP}
constructed Schauder bases in these spaces. H\'ajek and Medina
\cite[Corollary~3.10 and Theorem~1.5]{HMgrids} obtained Schauder
bases in free spaces over grids associated with Schauder bases by
constructing Lipschitz retractions onto successive finite subsets.

Smith \cite[Problem~3]{Smith} asked whether $\F(\ell_2)$ and $\F(c_0)$
have Schauder bases or at least finite-dimensional decompositions and,
more generally, whether the existence of a Schauder basis passes from
$X$ to $\F(X)$. We answer both questions affirmatively.

\begin{theorem}\label{thm:main}
Let $X$ be a real Banach space with a Schauder basis. Then $\F(X)$ has a
Schauder basis. More precisely, if the given basis has basis constant
$b$, then $\F(X)$ admits a basis with basis constant at most $K b$,
where $K$ is an absolute constant.
\end{theorem}

We construct uniformly bounded projections onto the free spaces of
finite grids by extending Lipschitz functions linearly from those grids.
Consider two consecutive parallel layers of a grid.
We first extend the data on each layer. Before interpolating between
the two extensions, we smooth them in the directions parallel to the
layers. If the mesh in these directions is sufficiently fine compared
with the distance between the layers, the smoothing changes the values
very little and gives a uniform estimate for the Lipschitz constants
along the layers. At the next stage we use two smoothing scales and
a finite-dimensional correction to ensure that restriction to the new
grid followed by extension fixes every function in the preceding range.

A finite-dimensional decomposition alone does not imply the existence
of a basis, as shown by Szarek \cite[Theorem~1.1]{Szarek}. In our case
the ranges $Y_n$ of the partial sum projections have uniformly bounded
basis constants. If $Z_n$ is the $n$th difference space, then
$Z_n\oplus_1 Y_{n-1}$ is uniformly isomorphic to $Y_n$. We show that
$\F(X)$ absorbs the $\ell_1$-sum of the spaces $Y_{n-1}$. This gives
the required basis.

\section{Linear extension from anisotropic grids}\label{sec:grids}

We shall use two elementary properties of free spaces. If $u\colon M\to Y$ is a
Lipschitz map into a Banach space with $u(0)=0$, then
$\widehat u\delta_x=u(x)$ defines a unique bounded linear operator
$\widehat u\colon\F(M)\to Y$ with $\norm{\widehat u}=\Lip(u)$.
Indeed, one tests finite sums against the unit ball of $Y^*$.
Also, for $0\in G\subset M$ we identify $\F(G)$ isometrically with
the closed linear span of $\{\delta_a:a\in G\}$ in $\F(M)$. This
follows from the McShane extension theorem \cite{McShane}. For an
$L$-Lipschitz function $f\colon G\to\R$ one may take
\begin{equation}\label{eq:mcshane}
       x\longmapsto\inf_{a\in G}\bigl(f(a)+L d(x,a)\bigr).
\end{equation}

Suppose $X\ne\{0\}$. Normalize the given basis $(e_i)$, which does
not change its partial sum projections $P_j$. Put $P_0=0$,
$E_d=P_dX$ for $0\le d\le\dim X$, and $b=\sup_j\norm{P_j}_{\rm old}$.
The equivalent norm
\[
  \norm{x}=\sup_{0\le i<j}\norm{(P_j-P_i)x}_{\rm old}
\]
satisfies
\begin{equation}\label{eq:renorm}
   \norm{x}_{\rm old}\le\norm{x}\le 2b\norm{x}_{\rm old}.
\end{equation}
All interval projections are contractive for this norm, since the
product of two interval projections is the projection onto their
intersection. Moreover, $\norm{e_i}=1$. We use this norm throughout
the construction. In particular,
\begin{equation}\label{eq:coord}
   \max_{1\le i\le d}\abs{x_i}\le\norm{x}\le\sum_{i=1}^d\abs{x_i}
   \qquad\Bigl(x=\sum_{i=1}^d x_i e_i\in E_d\Bigr).
\end{equation}

On each finite-dimensional space $V$ of positive dimension used below
choose a nonnegative smooth function $\varphi$ supported in the unit
ball, of integral one with respect to Lebesgue measure. Put
\[
   \varphi_t(z)=t^{-\dim V}\varphi(z/t),\qquad
   K_V=\int_V\norm{D\varphi(z)}_{V^*}\,dz,\qquad
   S_t u=\varphi_t*u-(\varphi_t*u)(0)
\]
for $t>0$. We also write $\Lip(M)$ for the space of all real-valued
Lipschitz functions on $M$, with $\lip{\cdot}$ denoting the Lipschitz
seminorm. For $u\in\Lip(V)$ and bounded measurable $v$ on $V$ we have
\begin{equation}\label{eq:smooth}
   \lip{\varphi_t*u}\le\lip{u},\qquad
   \lip{\varphi_t*v}\le t^{-1}K_V\norm{v}_\infty .
\end{equation}
The first inequality follows by averaging differences and the second
by differentiating the kernel. If $u$ is continuously differentiable
with uniformly continuous derivative, then
\begin{equation}\label{eq:c1}
  \lip{S_tu-u}\le
  \sup_{\norm{x-y}\le t}\norm{Du(x)-Du(y)}_{V^*}
  \longrightarrow 0\qquad(t\downarrow0).
\end{equation}
The convergence is uniform on the unit ball of any fixed
finite-dimensional subspace of $\Lip_0(V)$ consisting of such
functions, as is seen by expanding in a basis of that subspace.

For $1\le d\le\dim X$ and $h=(h_1,\ldots,h_d)$ with $h_i>0$ put
\[
   \Lambda_h=\Bigl\{\sum_{i=1}^d k_i h_i e_i:k_i\in\Z\Bigr\},
   \qquad \eta(h)=\sum_{i=1}^d h_i .
\]

\begin{lemma}\label{lem:grid}
Let $1\le d\le\dim X$ and let $\rho_1,\ldots,\rho_d>0$. There are integers
$1\le b_1<\cdots<b_d$ with $h_i=2^{-b_i}<\rho_i$ and a positive
linear extension operator
\[
      L_h\colon\Lip(\Lambda_h)\longrightarrow\Lip(E_d)
\]
which preserves constants and satisfies $\lip{L_h f}\le5\lip{f}$.
Moreover, for every $a\in\Lambda_h$,
\begin{equation}\label{eq:flat}
 (L_h f)(x)=f(a)\quad\text{whenever}\quad
          \abs{x_i-a_i}\le h_i/8\quad (1\le i\le d).
\end{equation}
\end{lemma}

\begin{proof}
Put $V_i=\spn\{e_i,\ldots,e_d\}$, $\varepsilon_i=2^{-i}$ and
$s_i=\varepsilon_i h_i/40$. Choose the mesh sizes in the order
$h_1,\ldots,h_d$ so that
\begin{equation}\label{eq:mesh}
   6 K_{V_{i+1}}\sum_{j=i+1}^d h_j\le s_i\qquad(1\le i<d).
\end{equation}
Indeed, when choosing $h_j$ we may impose the finitely many
conditions $6K_{V_{i+1}}h_j\le 2^{i-j}s_i$ for $i<j$, in addition
to $h_j<\rho_j$ and $b_j>b_{j-1}$ if $j>1$.

We construct the operators in the reverse order. On $\Lambda_h\cap V_i$
we shall obtain a positive, constant-preserving linear extension to
$V_i$ satisfying \eqref{eq:flat} in the coordinates $i,\ldots,d$,
with Lipschitz bound
\[
                    C_i=4+\sum_{j=i}^d\varepsilon_j\le5 .
\]
In $V_d$ keep the value at the left endpoint on the first quarter of
each interval and the value at the right endpoint on the last quarter.
Interpolate linearly on the middle half. This gives a bound of $2$.

Suppose that the operator on $V_{i+1}$ has been constructed. Let
$f\in\Lip(\Lambda_h\cap V_i)$, and assume $\lip{f}\le1$ for the
estimates. For every $k\in\Z$ apply the same operator to the data
\[
            y\longmapsto f(kh_i e_i+y),\qquad y\in\Lambda_h\cap V_{i+1}.
\]
Denote the extension by $g_k$ and put $u_k=\varphi_{s_i}*g_k$ on
$V_{i+1}$. We have
\begin{equation}\label{eq:slices}
 \norm{g_k-g_{k+1}}_\infty\le h_i,\quad
 \norm{u_k-u_{k+1}}_\infty\le h_i,\quad
 \norm{u_k-g_k}_\infty\le5s_i .
\end{equation}
Indeed, the difference of the data on consecutive layers lies between
the constants $-h_i$ and $h_i$. Both extension and convolution are
positive and preserve constants. The last estimate follows from
$\lip{g_k}\le5$ and the support of the kernel.

We claim that $\lip{u_k}\le2$. Let $H_k$ be a $1$-Lipschitz extension
of the same layer data to $V_{i+1}$, given for instance by
\eqref{eq:mcshane}. Every point of $V_{i+1}$ is within
$\sum_{j>i}h_j$ of a grid point, at which $g_k$ and $H_k$ agree.
Thus $\norm{g_k-H_k}_\infty\le6\sum_{j>i}h_j$. By \eqref{eq:smooth}
and \eqref{eq:mesh},
\[
 \lip{u_k}
 \le \lip{\varphi_{s_i}*H_k}+\lip{\varphi_{s_i}*(g_k-H_k)}
 \le 1+\frac{6K_{V_{i+1}}}{s_i}\sum_{j>i}h_j\le2 .
\]
The functions $H_k$ are used only in this estimate.

Write $x=(k+\theta)h_i e_i+y$ with $0\le\theta\le1$ and $y\in V_{i+1}$.
For fixed $y$ define the extension by piecewise affine interpolation
in $\theta$ through the following values.
\[
 \begin{array}{c|cccccc}
 \theta & 0 & 1/8 & 1/4 & 3/4 & 7/8 & 1\\ \hline
 \text{value} & g_k(y)&g_k(y)&u_k(y)&u_{k+1}(y)&g_{k+1}(y)&g_{k+1}(y)
 \end{array}
\]
The formulas agree at the common endpoints of adjacent intervals.
This defines a positive linear operator preserving constants.
The constant end pieces and the induction hypothesis give
\eqref{eq:flat} in the required coordinates.

On the middle half the Lipschitz constants in $x_i$ and $y$ are at
most $2$ each. On the outer quarters they are bounded respectively by
$8\cdot5s_i/h_i=\varepsilon_i$ and $C_{i+1}$, by \eqref{eq:slices}.
Since the projections of $V_i$ onto $\R e_i$ and $V_{i+1}$ are
contractive, varying the two variables separately gives the sum of
the corresponding bounds. Subdividing a line segment at the interfaces
gives the global bound
$\max\{4,C_{i+1}+\varepsilon_i\}=C_i$.
\end{proof}

\section{Finite grids}\label{sec:finite}

We use a finite-dimensional version of the diamond retractions of
H\'ajek and Medina \cite[Section~3]{HMcompact}. Their construction of
retractional bases in \cite[Section~3]{HMgrids} also uses the last
nonzero coordinate of a grid point. We give the estimates for the
unequal mesh sizes of Lemma~\ref{lem:grid}.

Fix $d$ and $R\in\N$. For $x\in E_d$ put
\[
  \omega_k(x)=\sum_{i=1}^k 2^i\abs{x_i},\qquad \omega_0(x)=0,
  \qquad D_{d,R}=\{x\in E_d:\omega_d(x)\le R\}.
\]
Define $r=r_{d,R}\colon E_d\to D_{d,R}$ to be the identity on $D_{d,R}$.
For $x\notin D_{d,R}$ let $k$ be the first index with $\omega_k(x)\ge R$
and put
\begin{equation}\label{eq:diamond}
   r(x)=P_{k-1}x+2^{-k}\sgn(x_k)\bigl(R-\omega_{k-1}(x)\bigr)e_k .
\end{equation}
For $h$ as in Lemma~\ref{lem:grid} let $G=\Lambda_h\cap D_{d,R}$.

\begin{lemma}\label{lem:diamond}
We have $\Lip(r)\le2$ and $r(\Lambda_h)=G$. There is a linear
extension operator $U\colon\Lip_0(G)\to\Lip_0(E_d)$ with $\norm{U}\le20$
such that $(Uf)\circ r=Uf$ and
\begin{equation}\label{eq:nodes}
      (Uf)(x)=f(a)\qquad
      (a\in G,\ \norm{x-a}\le h_d/16).
\end{equation}
\end{lemma}

\begin{proof}
The $i$th coordinate of $r(x)$ is
\[
 \max\{-c_i(x),\min\{x_i,c_i(x)\}\},\qquad
 c_i(x)=2^{-i}\max\{R-\omega_{i-1}(x),0\}.
\]
Thus $r$ is continuous and piecewise affine on finitely many
polyhedral regions. For a fixed $k$ and fixed signs of the coordinates,
the linear part of \eqref{eq:diamond} has norm at most
\[
                \norm{P_{k-1}}+\sum_{i<k}2^{i-k}\le2
\]
by \eqref{eq:coord}. Subdividing line segments gives $\Lip(r)\le2$.

Since $b_k\ge k$ and $b_k-b_i\ge k-i$ for $i<k$, both
$1/(2^kh_k)$ and $2^ih_i/(2^kh_k)$ are integers. Hence for
$x\in\Lambda_h$ the number $R-\omega_{k-1}(x)$ is an integer
multiple of $2^kh_k$. It follows that $r(\Lambda_h)=G$.

Define
\[
                 Uf=\bigl[L_h\bigl(f\circ(r|_{\Lambda_h})\bigr)\bigr]\circ r .
\]
This is an extension with norm at most $2\cdot5\cdot2$, and the
invariance follows from $r^2=r$. If $a\in G$ and $\norm{x-a}\le h_d/16$,
then $\norm{r(x)-a}\le h_d/8$. Now \eqref{eq:coord} and
\eqref{eq:flat} give \eqref{eq:nodes}.
\end{proof}

\begin{lemma}\label{lem:tree}
The space $\F(G)$ has a basis with basis constant at most $4$.
\end{lemma}

\begin{proof}
List $0$ first and order the remaining points $a$ lexicographically
by the pairs
\[
       (k(a),m(a)),\qquad k(a)=\max\{i:a_i\ne0\},\qquad
       m(a)=\abs{a_{k(a)}}/h_{k(a)} ,
\]
breaking ties arbitrarily. For $a\ne0$ define its parent by
\[
      p(a)=a-\sgn(a_{k(a)})h_{k(a)}e_{k(a)} .
\]
The point $p(a)$ belongs to $G$ and precedes $a$. For each initial
segment $B$ containing $0$, let $q_B(x)$ be the first point in $B$
obtained by starting at $x$ and repeatedly passing to the parent.

Suppose $B\ne\{0\}$ and let $(k,m)$ be the pair associated with its
last point. Put
\[
    q'(x)=P_{k-1}x+\max\{-mh_k,\min\{x_k,mh_k\}\}e_k .
\]
This map takes $G$ into $G$ and is $2$-Lipschitz by \eqref{eq:coord}.
The path from $x$ to $0$ first removes all coordinates after $k$
and then reduces $\abs{x_k}$ if necessary. Thus $q_B(x)=q'(x)$ if
$q'(x)\in B$. Otherwise $q'(x)$ has pair $(k,m)$ and a single further
step gives $q_B(x)=p(q'(x))$.

If $P_kx=P_ky$, then $q_B(x)=q_B(y)$. Otherwise $\norm{x-y}\ge h_k$
by \eqref{eq:coord} and the monotonicity of the mesh sizes. Hence
\[
        \norm{q_B(x)-q_B(y)}\le2\norm{x-y}+2h_k\le4\norm{x-y}.
\]
The same bound is immediate for $B=\{0\}$.

Since $G$ is finite, all functions on $G$ are Lipschitz, so the
functionals $\delta_a$, $a\in G\setminus\{0\}$, are linearly
independent. By triangularity the vectors
\[
                       \delta_a-\delta_{p(a)},\qquad a\ne0,
\]
in the indicated order form a basis of $\F(G)$. The linearization of
$q_B$ fixes these vectors for $a\in B$ and annihilates the others,
since $q_B(a)=q_B(p(a))$ when $a\notin B$. Its norm is at most $4$.
\end{proof}

\section{Compatible extension operators}\label{sec:compatibility}

To construct the next grid we need to approximate a fixed
finite-dimensional space of functions in the Lipschitz norm on all of
$E_d$. We first record a condition which allows us to estimate the
error outside a large diamond.

For $A>0$ we say that $g\colon E_d\to\R$ satisfies $\sat{A}$ if,
for every $1\le j\le d$,
\begin{equation}\label{eq:saturation}
 \left.
 \begin{array}{l}
  x_i=y_i\quad(i<j),\\
  x_j,y_j\ge A\quad\text{or}\quad x_j,y_j\le-A
 \end{array}
 \right\}
 \quad\Longrightarrow\quad g(x)=g(y).
\end{equation}
There is no restriction on the coordinates after $j$. The condition
is preserved by increasing $A$ and by passing from a function $g$ on
$E_m$ to $g\circ P_m$ on $E_d$ for $d\ge m$.

\begin{lemma}\label{lem:saturation}
If $g$ satisfies $\sat{A}$, then
\begin{equation}\label{eq:invar}
          g\circ r_{d,R}=g\qquad\text{whenever}\qquad
          R>A\sum_{i=1}^d 2^i .
\end{equation}
For every continuous $v\colon D_{d,R}\to\R$ the function
$v\circ r_{d,R}$ satisfies $\sat{R}$, and $S_t(v\circ r_{d,R})$
satisfies $\sat{R+1}$ for $0<t\le1$.
\end{lemma}

\begin{proof}
If all $\abs{x_i}<A$, then $r_{d,R}(x)=x$ under the assumption
in \eqref{eq:invar}. Otherwise take the first $j$ with $\abs{x_j}\ge A$.
As $\omega_{j-1}(x)+2^j A<R$, the retraction preserves the first
$j-1$ coordinates and leaves the $j$th coordinate with the same sign
and modulus at least $A$. This proves \eqref{eq:invar}.

If $x,y$ satisfy the hypotheses in \eqref{eq:saturation} with $A=R$,
the retraction stops at or before $j$ and has the same value at $x$
and $y$. Finally, if $A=R+1$ and $\norm{z}\le1$, the points $x-z,y-z$
satisfy the same hypotheses with threshold $R$. Integrating against
$\varphi_t$ proves the assertion about $S_t$.
\end{proof}

\begin{proposition}\label{prop:approx}
Let $H$ be a finite-dimensional subspace of $\Lip_0(E_d)$ consisting
of continuously differentiable functions with uniformly continuous
derivatives. Assume that all $g\in H$ satisfy $\sat{A}$ for some
$A>0$, and let $R\in\N$ satisfy \eqref{eq:invar}. Given $\gamma>0$
and $\rho_1,\ldots,\rho_d>0$, there are mesh sizes $h_i<\rho_i$ as in
Lemma~\ref{lem:grid} and a linear extension operator
\[
 B\colon\Lip_0(G)\longrightarrow\Lip_0(E_d),\qquad
 G=\Lambda_h\cap D_{d,R},
\]
such that
\begin{equation}\label{eq:approx}
     \norm{B}\le440,\qquad
     \lip{B(g|_G)-g}\le\gamma\lip{g}\quad(g\in H).
\end{equation}
Every $Bf$ is smooth, has uniformly continuous derivative and
satisfies $\sat{R+1}$.
\end{proposition}

\begin{proof}
For any admissible choice of $h$ let $Q$ denote restriction to $G$
and take $U$ from Lemma~\ref{lem:diamond}. For $g\in H$ both $UQg$
and $g$ are invariant under $r_{d,R}$. Rounding each coordinate
towards zero to a multiple of $h_i$ takes every point of $D_{d,R}$
to a point of $G$ at distance at most $\eta(h)$. At that point the
functions agree. Since $\norm{U}\le20$, we obtain
\begin{equation}\label{eq:uniform}
                \norm{UQg-g}_\infty\le21\eta(h)\lip{g}
\end{equation}
on the whole of $E_d$.

First choose $0<t\le1$ so that $\lip{S_tg-g}\le(\gamma/42)\lip{g}$
for all $g\in H$, using \eqref{eq:c1}. With $t$ fixed, take $h$ as
in Lemma~\ref{lem:grid} so small that
$21K_{E_d}\eta(h)/t\le\gamma/42$. By \eqref{eq:smooth} and
\eqref{eq:uniform} the operator $T=S_t U$ satisfies
\begin{equation}\label{eq:T}
 \lip{TQg-g}\le\lip{S_t(UQg-g)}+\lip{S_tg-g}
             \le(\gamma/21)\lip{g}\qquad(g\in H).
\end{equation}

The operator $T$ may change the values at the grid points. To correct
them, choose $0<\tau<\min\{t,h_d/16\}$ and put $J=S_\tau U$.
By \eqref{eq:nodes}, $Uf$ is constant on the ball of radius $\tau$
about each grid point and vanishes on the ball about $0$. Hence
$QJ=\Id$. Both $J$ and $T$ have norm at most $20$. Set
\begin{equation}\label{eq:B}
                     B=T+J(\Id-QT).
\end{equation}
Then $QB=\Id$ and $\norm{B}\le20+20(1+20)=440$. Moreover,
\[
                     BQg-g=(\Id-JQ)(TQg-g).
\]
Since $\norm{\Id-JQ}\le21$, the second estimate of \eqref{eq:approx}
follows from \eqref{eq:T}.

Each $Uf$ is bounded, since it factors through the compact set
$D_{d,R}$. Its convolutions have bounded derivatives of every positive
order. Lemma~\ref{lem:saturation} applies to both $T$ and $J$, so
\eqref{eq:B} gives all the asserted properties of $Bf$.
\end{proof}

\begin{proposition}\label{prop:nested}
There are finite sets $0\in G_1\subset G_2\subset\cdots\subset X$
with dense union and linear extension operators
$A_n\colon\Lip_0(G_n)\to\Lip_0(X)$ such that
\begin{equation}\label{eq:coherent}
         \norm{A_n}\le441,\qquad \ran A_n\subset\ran A_{n+1}.
\end{equation}
Each $\F(G_n)$ has a basis with basis constant at most $4$.
\end{proposition}

\begin{proof}
Put $d_n=\min\{n,\dim X\}$, with $d_n=n$ if $X$ is infinite-dimensional.
Write $Q_n$ for restriction from $X$ to $G_n$. In addition to
\eqref{eq:coherent} we require that every element of $\ran A_n$ be of
the form $g\circ P_{d_n}$, where $g$ is smooth on $E_{d_n}$, has
uniformly continuous derivative and satisfies $\sat{a_n}$ for a common
$a_n>0$.

Start with $G_0=\{0\}$, $A_0=0$ and $a_0=1$. Suppose the construction
has been carried out up to $n-1$ and put $d=d_n$. The restrictions to
$E_d$ of the functions in $\ran A_{n-1}$ form a space $H$ as in
Proposition~\ref{prop:approx} with $A=a_{n-1}$. Indeed, these
restrictions are obtained by composing the preceding functions on
$E_{d_{n-1}}$ with $P_{d_{n-1}}|_{E_d}$. For $u\in\ran A_{n-1}$,
\[
             u=(u|_{E_d})\circ P_d,\qquad
             \lip{u}=\lip{u|_{E_d}},
\]
since $P_d$ is contractive.

Choose an integer $R_n>a_{n-1}\sum_{i=1}^d2^i$ greater than $n$
and all preceding radii. Apply Proposition~\ref{prop:approx} with
$\gamma=1/441$, requiring also that $\eta(h)<2^{-n}$ and that
the mesh size in each of the first $d_{n-1}$ coordinates be smaller
than at the preceding step. The dyadic choice of the mesh sizes gives
\[
             G_{n-1}\subset G_n=\Lambda_h\cap D_{d,R_n}.
\]
Let $B_nf=(Bf)\circ P_d$ for the resulting operator $B$. We have
$Q_nB_n=\Id$, $\norm{B_n}\le440$ and
\begin{equation}\label{eq:small}
         \lip{(\Id-B_nQ_n)u}\le\tfrac1{441}\lip{u}
                         \qquad(u\in\ran A_{n-1}).
\end{equation}

Let $q_n\colon\Lip_0(G_n)\to\Lip_0(G_{n-1})$ be restriction and define
\begin{equation}\label{eq:induction}
               A_n=B_n+(\Id-B_nQ_n)A_{n-1}q_n .
\end{equation}
The second summand is annihilated by $Q_n$ and has norm at most
$\norm{A_{n-1}}/441\le1$ by \eqref{eq:small}. Thus $Q_nA_n=\Id$
and $\norm{A_n}\le441$. If $u\in\ran A_{n-1}$, then
$A_{n-1}q_nQ_nu=A_{n-1}Q_{n-1}u=u$, whence
\[
                 A_nQ_nu=B_nQ_nu+(\Id-B_nQ_n)u=u .
\]
This gives the inclusion of ranges. Since
$\ran A_n\subset\ran B_n+\ran A_{n-1}$, the additional requirements
hold with $a_n=R_n+1$.

Every finitely supported $x\in X$ belongs to $D_{d_n,R_n}$ for all
sufficiently large $n$. Rounding towards zero as in the proof of
Proposition~\ref{prop:approx} gives $\dist(x,G_n)<2^{-n}$ for those
$n$. This proves density. The last assertion follows from
Lemma~\ref{lem:tree}.
\end{proof}

\section{From projections to a basis}\label{sec:basis}

Let $Y=\F(X)$ and $Y_n=\F(G_n)\subset Y$, where $G_n$ is given by
Proposition~\ref{prop:nested}. Put $Y_0=\{0\}$, $\Pi_0=0$ and $C=441$.
Define $\Pi_n\colon Y\to Y_n$ for $n\ge1$ by
\[
 \langle\Pi_n\mu,f\rangle=\langle\mu,A_n f\rangle
                \qquad(\mu\in Y,\ f\in\Lip_0(G_n)).
\]
This is well defined since $G_n$ is finite and hence
$\Lip_0(G_n)^*=Y_n$. As $Q_nA_n=\Id$, the operator $\Pi_n$ fixes each
$\delta_a$ for $a\in G_n$. Viewed as an operator on $Y$, it has
adjoint $A_nQ_n$. We have
\begin{equation}\label{eq:proj}
   \norm{\Pi_n}\le C,\qquad
   \Pi_m\Pi_n=\Pi_n\Pi_m=\Pi_m\quad(m\le n),\qquad
   \Pi_n\mu\longrightarrow\mu\quad(\mu\in Y).
\end{equation}
Indeed, $\Pi_n\Pi_m=\Pi_m$ follows from $Y_m\subset Y_n$. In the
other order, \eqref{eq:coherent} gives
\[
       (\Pi_m\Pi_n)^*=A_nQ_nA_mQ_m=A_mQ_m=\Pi_m^* .
\]
Since $\bigcup_n G_n$ is dense in $X$ and $x\mapsto\delta_x$ is
isometric, $\bigcup_n Y_n$ is dense in $Y$. The convergence follows
from $\norm{\mu-\Pi_n\mu}\le(1+C)\dist(\mu,Y_n)$.

It follows that the spaces
\[
          Z_n=(\Pi_n-\Pi_{n-1})Y=Y_n\cap\ker\Pi_{n-1}
\]
form a finite-dimensional decomposition of $Y$. Indeed, the series
$\sum_{n\ge1}(\Pi_n-\Pi_{n-1})\mu$ converges to $\mu$, and
$\Pi_k-\Pi_{k-1}$ fixes $Z_k$ and annihilates all other $Z_n$.

The uniform basis estimate in Lemma~\ref{lem:tree} concerns $Y_n$.
To use it we shall adjoin a copy of $Y_{n-1}$ to each $Z_n$.
The isomorphism in the following lemma also follows from Kaufmann's
theorem $Y\cong\ell_1(Y)$ \cite[Theorem~3.1]{Kaufmann} and the uniform
complementability of the $Y_n$ in $Y$. We give a direct proof to keep
track of the constants.

\begin{lemma}\label{lem:absorb}
Let $W=(\bigoplus_{n\ge1}Y_{n-1})_{\ell_1}$. There is an isomorphism
$L\colon Y\to Y\oplus_1 W$ such that
$\max\{\norm{L},\norm{L^{-1}}\}\le1+12C$.
\end{lemma}

\begin{proof}
Choose $\nu\colon\N\to\N$ taking every value infinitely often and put
\[
                V=\Bigl(\bigoplus_{j\ge1}Y_{\nu(j)}\Bigr)_{\ell_1}.
\]
Reindexing the summands gives a surjective linear isometry
$U\colon V\to V\oplus_1 W$. We first construct operators
$I\colon V\to Y$ and $D\colon Y\to V$ satisfying
\[
                  DI=\Id_V,\qquad \norm{I}\le1,\qquad \norm{D}\le6C .
\]

Let $c_j=5j e_1$. Choose $\lambda_j>0$ so small that
$\lambda_j G_{\nu(j)}$ lies in the closed unit ball of $X$. The map
\[
       a\longmapsto
       \lambda_j^{-1}(\delta_{c_j+\lambda_j a}-\delta_{c_j}),
       \qquad a\in G_{\nu(j)},
\]
is an isometry taking $0$ to $0$. Its linearization
$I_j\colon Y_{\nu(j)}\to Y$ is a contraction. Hence
$I((y_j)_j)=\sum_j I_j y_j$ defines a contraction on $V$ with values in $Y$.

Put $\chi(t)=\max\{0,\min\{1,2-t\}\}$ for $t\ge0$ and set
\[
 v_j(x)=\lambda_j\Pi_{\nu(j)}\delta_{(x-c_j)/\lambda_j},\qquad
 u_j(x)=\chi(\norm{x-c_j})v_j(x),\qquad u(x)=(u_j(x))_{j\ge1}.
\]
The map $v_j$ is $C$-Lipschitz and $v_j(c_j)=0$. If one of two
points, say $x$, lies in the closed ball of radius $2$ about $c_j$,
then $\norm{v_j(x)}\le2C$ and
\begin{align*}
 \norm{u_j(x)-u_j(y)}
 &\le \abs{\chi(\norm{x-c_j})-\chi(\norm{y-c_j})}\,\norm{v_j(x)}
       +\norm{v_j(x)-v_j(y)}\\
 &\le3C\norm{x-y}.
\end{align*}
If both points lie outside the ball, the difference vanishes. These
balls are pairwise disjoint and avoid the origin. Hence $u(0)=0$
and at most two coordinates contribute to $u(x)-u(y)$. It follows
that $u\colon X\to V$ is $6C$-Lipschitz.

Set $D=\widehat u$. For $a\in G_{\nu(j)}$ the only possibly nonzero
coordinate of $u(c_j+\lambda_j a)$ is the $j$th, which equals
$\lambda_j\Pi_{\nu(j)}\delta_a=\lambda_j\delta_a$. As $u(c_j)=0$,
this proves $DI=\Id_V$.

Now
\[
      S\colon Y\longrightarrow\ker D\oplus_1 V,\qquad
      Sy=(y-IDy,Dy)
\]
has inverse $S^{-1}(z,v)=z+Iv$. Thus $\norm{S}\le1+12C$ and
$\norm{S^{-1}}\le1$. With the natural identification of iterated
$\ell_1$-sums the operator
\[
        L=(S^{-1}\oplus\Id_W)(\Id_{\ker D}\oplus U)S
\]
has the asserted bounds in both directions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $X=\{0\}$ the empty basis suffices. Otherwise, in $Y\oplus_1 W$
group $Z_n$ with the
$n$th summand of $W$ to form the block $M_n=Z_n\oplus_1 Y_{n-1}$.
Let $\mathcal P_n$ be the direct sum of $\Pi_n$ and the projection onto the
first $n$ coordinates of $W$, with $\mathcal P_0=0$. By \eqref{eq:proj},
the $\mathcal P_n$ are the partial sum projections of a finite-dimensional
decomposition with blocks $M_n$ and $\sup_n\norm{\mathcal P_n}\le C$.

For each $n$ the map
\[
       T_n\colon M_n\longrightarrow Y_n,\qquad T_n(z,y)=z+y,
\]
is a contractive isomorphism with inverse
\[
         T_n^{-1}w=(w-\Pi_{n-1}w,\Pi_{n-1}w),\qquad
         \norm{T_n^{-1}}\le 1+2C .
\]
Pulling back the basis of $Y_n$ from Lemma~\ref{lem:tree} gives a
basis of $M_n$ with basis constant at most $4(1+2C)$.

Concatenate these bases in increasing order of $n$. If $P$ is a
partial sum projection in $M_n$, the corresponding partial sum
projection of the concatenation is
\[
                      \mathcal P_{n-1}+P(\mathcal P_n-\mathcal P_{n-1}).
\]
Its norm is at most $C+8C(1+2C)$. The partial sums converge to the
identity on finite sums of blocks and hence, by this uniform bound,
on the whole of $Y\oplus_1 W$. Uniqueness follows by applying
$\mathcal P_n-\mathcal P_{n-1}$ and using uniqueness in each $M_n$.

Transport the resulting basis to $Y$ by $L^{-1}$ from
Lemma~\ref{lem:absorb}. Finally the identity between the original
and renormed copies of $X$ induces an isomorphism of their free
spaces with distortion at most $2b$ by \eqref{eq:renorm}.
This proves the assertion with, for instance,
\[
               K=2(1+12C)^2\bigl(C+8C(1+2C)\bigr).
               \qedhere
\]
\end{proof}

\begin{remark}\label{rem:complex}
If $X$ is a complex Banach space with a complex Schauder basis $(e_i)$,
then $(e_1,\mathrm i e_1,e_2,\mathrm i e_2,\ldots)$ is a Schauder basis
of its underlying real space. Indeed, the even partial sums are the
original partial sums, and the intervening projections have norm at
most $3b$, since $\norm{P_j-P_{j-1}}\le2b$. The theorem therefore
gives a basis constant at most $3Kb$ for the real free space over $X$.

The conclusion also holds for the free space defined using
complex-valued Lipschitz functions. For real finite linear combinations
$u,v$ of point evaluations one has
\[
 \max\{\norm{u}_{\R},\norm{v}_{\R}\}
 \le\norm{u+\mathrm i v}_{\C}
 \le\norm{u}_{\R}+\norm{v}_{\R}.
\]
For the lower bound test against real functions. For a real combination
of evaluations the real and complex norms agree, since one can
multiply a complex test function by a unimodular scalar and then take
its real part. This gives the upper bound. Passing to the completion
shows that the real basis is a basis over $\C$ as well, with at most
twice the real basis constant. Thus $6Kb$ suffices for the complex
free space over a complex Banach space with basis constant $b$.
\end{remark}

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.3 in response to a request
to solve the problem. It has so far undergone almost no human revision, and the mathematical
arguments have not been subjected to systematic independent verification.

\end{document}